\documentclass{article}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{comment}
\usepackage{booktabs}
\usepackage{etoolbox}
\usepackage{geometry}
\usepackage{authblk}
\usepackage{comment}

\title{\Large An elliptic curve of rank at least eight with torsion \(\mathbb{Z}/12\mathbb{Z}\) over a quadratic field}
\author{Nikola Ad\v zaga}
\makeatletter

\patchcmd{\@setauthors}{\scshape}{\relax}{}{}
\patchcmd{\@author}{\MakeUppercase}{\relax}{}{}
\renewcommand{\author}[1]{\def\@author{#1}}

\makeatother
\AtEndDocument{%
  \par\bigskip
  \noindent\textsc{Department of Mathematics, University of Zagreb Faculty of Civil Engineering}\par
  \noindent\emph{Email address:} \texttt{nikola.adzaga@grad.unizg.hr}\par
}

\date{30th December 2026}

\usepackage{xurl}
\usepackage{hyperref}

\usepackage{cleveref}
\usepackage[
  backend=biber,
  style=alphabetic,
  giveninits=true,
  maxbibnames=999
]{biblatex}
\AtBeginBibliography{\sloppy}

\theoremstyle{plain}
\usepackage{aliascnt}
\newtheorem{theorem}{Theorem}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmata}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{proposition}{Proposition}{Propositions}
\crefname{remark}{Remark}{Remarks}
\crefname{table}{Table}{Tables}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\twotimessix}{\Z/2\Z \times \Z/6\Z}

\DeclareMathOperator{\rank}{rank}

\renewcommand{\ge}{\geqslant}
\renewcommand{\le}{\leqslant}

\newcommand{\tors}{\mathrm{tors}}
\newcommand{\repo}[1]{\href{https://github.com/NikolaAdzaga/rank_geq_8-Z12/blob/main/#1}{\texttt{\detokenize{#1}}}}

\begin{document}

\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{%
\textit{2020 Mathematics Subject Classification:}
11G05, 14H52, 11Y50.

\textit{Keywords and phrases:}
elliptic curves, quadratic fields, torsion subgroups, rank, quadratic twists.%
}
\addtocounter{footnote}{-1}
\endgroup

\begin{abstract}
We show that the elliptic curve over \(\Q\) with torsion \(\Z/12\Z\) and four independent points of infinite order found by Fisher has rank at least \(8\) and torsion \(\Z/12\Z\) over an explicit imaginary quadratic field, and over infinitely many quadratic fields.
For this torsion group, the largest rank over a quadratic field known so far was \(7\).
The four additional points lie on a quadratic twist.
More generally, every elliptic curve over \(\Q\) with torsion \(\twotimessix\) or \(\Z/12\Z\) has infinitely many quadratic twists with four explicit independent points, parametrized by the rational points of an elliptic curve with positive rank.
For the five known curves with torsion \(\twotimessix\) and rank at least \(6\), this gives rank at least \(10\) over infinitely many quadratic fields, which equals the largest known value. Assuming the parity conjecture, the rank is at least \(9\) for Fisher's curve and at least \(11\) for two of these five curves, but in both cases one of the independent points is not explicit.
\end{abstract}

\section{Introduction and the main results}

By Mazur's theorem \cite{Mazur77}, the torsion subgroup of an elliptic curve over \(\Q\) is one of fifteen groups, among them \(\Z/12\Z\) and \(\twotimessix\).
By the work of Kamienny \cite{Kamienny92} and Kenku and Momose \cite{KenkuMomose88}, the torsion subgroup of an elliptic curve over a quadratic field is one of \(26\) groups.
A natural question is how large the rank can be for each of these torsion groups.
The current records are collected in Dujella's tables, \cite{DujellaTors} over \(\Q\) and \cite{DujellaQuad} over quadratic fields (see also \cite{ADJBP14,BBDN14}).
Over \(\Q\), the tables list rank \(4\) for \(\Z/12\Z\), attained by a curve found by Fisher in 2008, and rank \(6\) for \(\twotimessix\).
Over quadratic fields, they listed rank \(7\) for \(\Z/12\Z\) and rank \(10\) for \(\twotimessix\), both from \cite{ADJBP14}.

If \(E\) is an elliptic curve over \(\Q\) and \(d\) is a non-square rational number, then
\begin{equation}\label{eq:ranksum}
\rank E\big(\Q(\sqrt d)\big)=\rank E(\Q)+\rank E^{d}(\Q),
\end{equation}
where \(E^d\) is the quadratic twist of \(E\) by \(d\).
The construction of our example is straightforward. If \(E(\Q)_\tors\cong\Z/12\Z\), then \(E\) has exactly one rational point of order \(2\), so its \(2\)-division field \(F=\Q(E[2])\) is quadratic. Over \(F\) the torsion subgroup contains \(\Z/2\Z\times\Z/12\Z\) and therefore equals it. Over every other quadratic field the torsion subgroup remains cyclic of order \(12\) (see \cref{lem:torsion}(b)). For Fisher's curve \(F\) is real. Thus, by \eqref{eq:ranksum}, it suffices to find a negative \(d\) for which \(E^d\) has four independent rational points of infinite order.
More generally, for the two torsion groups above, we show that four such points exist on infinitely many twists.
Our main result is the following.

\begin{theorem}\label{thm:record}
Let \(E\) be Fisher's curve
\begin{equation}\label{eq:fisher}
E:\ y^2+xy=x^3+a_4x+a_6,
\end{equation}
where
\begin{align*}
a_4&=-4422329901784763147754792226039053294186858800,\\
a_6&=98943710602886706347390586357680210847183616798063680624530387016000,
\end{align*}
for which \(E(\Q)_\tors\cong\Z/12\Z\), and let \(K=\Q(\sqrt{d_0})\), where \(d_0\) is the negative squarefree integer with \(250\) digits
\begin{equation}\label{eq:d0}
\begin{aligned}
d_0=-\,&5\cdot 47\cdot 331\cdot 367\cdot 56543\cdot 541669\cdot 71755183\cdot 7084692437\cdot 10416782549\\
&\cdot 108031483493\cdot 152831335669\cdot 335633108011\cdot 2717180669141\\
&\cdot 3623231878789\cdot 1002445216271287\cdot 11882118991102741\\
&\cdot 1299191550229849691\cdot 4837808951939281343\cdot 20543761575297259743443\\
&\cdot 904488635167697713130911\cdot 4868862492876337836806657192017.
\end{aligned}
\end{equation}
Then \(E(K)_\tors\cong\Z/12\Z\) and \(\rank E(K)\ge 8\).
Moreover, there are infinitely many quadratic fields \(K\) with these two properties.
\end{theorem}

The general result is the following.

\begin{theorem}\label{thm:plus4}
Let \(E\) be an elliptic curve over \(\Q\) with \(E(\Q)_\tors\cong\twotimessix\) or \(\Z/12\Z\).
Then there are infinitely many quadratic fields \(K\) such that
\[
\rank E(K)\ge \rank E(\Q)+4\quad\text{and}\quad E(K)_\tors=E(\Q)_\tors .
\]
\end{theorem}

The fields \(K\) and the four points are explicit, and they are parametrized by the rational points of an elliptic curve with positive rank (see \cref{prop:B}).
The first step of the proof gives three points, on twists parametrized by a rational parameter.

\begin{proposition}\label{prop:plus3}
Let \(E\) be as in \cref{thm:plus4}. Then there is a non-constant rational function \(g\in\Q(m)\), given explicitly in \Cref{sec:model}, such that \(\rank E\big(\Q(\sqrt{g(m)})\big)\ge\rank E(\Q)+3\) for all but finitely many \(m\in\Q\). Infinitely many quadratic fields arise in this way.
\end{proposition}

Applied to the curves of rank at least \(6\) with torsion \(\twotimessix\) listed in \cite{DujellaTors}, \cref{thm:plus4} gives the value of the table \cite{DujellaQuad}.

\begin{corollary}\label{cor:ties}
Each of the five elliptic curves over \(\Q\) with torsion subgroup \(\twotimessix\) and rank at least \(6\) given in \cref{tab:ties} has torsion subgroup \(\twotimessix\) and rank at least \(10\) over infinitely many quadratic fields. One such field for each curve is given in \cref{tab:ties}.
\end{corollary}

\begin{remark}[Conditional values]\label{rem:conditional}
The twist \(E^{d_0}\) of \cref{thm:record} has root number \(-1\) (see (V14) in \Cref{sec:verification}). By the \(2\)-parity theorem of Monsky \cite{Monsky96}, which applies to every elliptic curve over \(\Q\) by the modularity theorem \cite{BCDT01} (see also \cite[Theorem~4.19]{DD10}), the corank of the \(2\)-power Selmer group of \(E^{d_0}\) over \(\Q\) is odd, hence at least \(5\).
The \(2\)-power Selmer corank of \(E\) over \(K\) is the sum of the coranks of \(E\) and \(E^{d_0}\) over \(\Q\), and thus it is at least \(9\). Therefore \(\rank E(K)\ge 9\), \emph{provided that} the \(2\)-primary part of the Tate--Shafarevich group of \(E^{d_0}\) over \(\Q\) is finite.
In the same way, for the second and the fifth curve of \cref{tab:ties} the twist has root number \(-1\). Over the field of \cref{tab:ties} the \(2\)-power Selmer corank is at least \(11\), and the rank is at least \(11\) provided that the \(2\)-primary part of the Tate--Shafarevich group of the twist is finite.
\end{remark}

Quadratic twists of rank at least \(2\), \(3\) and, for certain families of curves, \(4\) were constructed by Mestre \cite{Mestre92,Mestre98} and by Rubin and Silverberg \cite{RS01,RS07}. In \cite{RS07} the twists are parametrized by an elliptic curve of positive rank, as in \cref{thm:plus4}.
We do not claim that the construction behind \cref{thm:plus4} is new. Our main contribution is the rank \(8\) in \cref{thm:record}.

Unless stated otherwise, the computations were carried out in PARI/GP \cite{PARI}. The identities and numerical data listed in \Cref{sec:verification} are verified in a single file, \repo{verify.gp}, with output in \repo{verify.log}, and the total running time is below one second. Since the main result is easier to verify than the immediate results, a separate Magma file \repo{rank_geq_8_Z12.m} confirms eight independent points from \cref{thm:record}.

\section{The model, the twists and the four points}\label{sec:model}
Our aim in this section is to construct an explicit quadratic twist of the general elliptic curve with torsion subgroup \(\twotimessix\) having four independent points over \(\Q(T)\). We will use the parametrization of such elliptic curves twice, first to describe the curve itself and then to obtain two points on a quadratic twist. Two M\"obius transformations permuting the points of order \(2\) will give us two further points.

\subsection{The model}
The parametrization of elliptic curves with $\twotimessix$ torsion has been known at least since \cite[p.~217]{Kubert}, but we use a different parameter ($t_0 = \frac{\alpha-5}{4}$, where $\alpha$ is Kubert's parameter). In Kubert's model the point of order \(6\) is placed at the origin, which singles out one point of order $2$. In our model the points of order \(3\) are \((0,\pm1)\), and the three points of order \(2\) appear symmetrically. This symmetry is used in \cref{subsec:twoMobMaps}. Let
\begin{equation}\label{eq:D}
D(t)=\frac{4(t^2+t+1)^3}{t^2(t+1)^2}.
\end{equation}
We call \(t_0\in\Q\) \emph{admissible} if \(t_0\notin\{0,\,1,\,-1,\,-2,\,-\tfrac12\}\), and for admissible \(t_0\) we let
\begin{equation}\label{eq:Et0}
E_{t_0}:\ y^2=f(x)=(x-1)^2-\frac{4}{D(t_0)}\,x^3 .
\end{equation}
The substitutions \(t\mapsto 1/t\) and \(t\mapsto -1-t\) generate a group of order \(6\), and the orbit of \(t_0\) is
\begin{equation}\label{eq:orbit}
\left\{\,t_0,\ \ \frac{1}{t_0},\ \ -1-t_0,\ \ -\frac{1}{1+t_0},\ \ -\frac{1+t_0}{t_0},\ \ -\frac{t_0}{1+t_0}\,\right\}.
\end{equation}
For \(z\in\Q\) let \(f_z(x)=(x-1)^2-4zx^3\), so that \(f=f_{1/D(t_0)}\).

\begin{lemma}\label{lem:model}
Let \(D\) and \(E_{t_0}\) be as in \eqref{eq:D} and \eqref{eq:Et0}, and let $t_0$ be admissible.
\begin{itemize}
\item[\textnormal{(a)}] \(E_{t_0}\) is an elliptic curve with \(E_{t_0}(\Q)_\tors\cong\twotimessix\), the points \((0,\pm1)\) have order \(3\), and the roots of \(f\) are
\begin{equation}\label{eq:roots}
e_1=\frac{h_0}{t_0^2},\quad e_2=h_0,\quad e_3=\frac{h_0}{(t_0+1)^2},\quad\text{where } h_0=t_0^2+t_0+1.
\end{equation} 
\item[\textnormal{(b)}] Every elliptic curve over \(\Q\) with torsion subgroup \(\twotimessix\) is isomorphic to \(E_{t_0}\) for an admissible \(t_0\). Moreover, \(E_{t_0}\cong E_{t_0'}\) if and only if \(t_0'\) lies in the orbit \eqref{eq:orbit} of \(t_0\), which has six elements.
\item[\textnormal{(c)}] If \(E'\) is an elliptic curve over \(\Q\) with \(E'(\Q)_\tors=\langle P\rangle\cong\Z/12\Z\), then \(E'/\langle 6P\rangle\) has torsion subgroup \(\twotimessix\).
\end{itemize}
\end{lemma}

\begin{proof}
The identities used in this proof are verified in (V1).

(a) One checks \eqref{eq:roots} directly. The discriminant of \(f_z\) is \(16z(1-27z)\), which for \(z=1/D(t_0)\) equals
\[
\left(\frac{t_0(t_0-1)(t_0+1)(t_0+2)(2t_0+1)}{h_0^3}\right)^{2},
\]
is non-zero exactly for admissible \(t_0\). Hence \(E_{t_0}\) is an elliptic curve with three rational points of order \(2\). Since \((1-x)^2-f(x)=4x^3/D(t_0)\), the line \(y=1-x\) meets \(E_{t_0}\) only at \((0,1)\). Thus \((0,1)\) is a point of order \(3\), and so is \((0,-1)\). Therefore \(E_{t_0}(\Q)\) contains \(\twotimessix\), and equality follows from Mazur's theorem.

(b) Let \(E\) be an elliptic curve over \(\Q\) with torsion subgroup \(\twotimessix\). By \cite[p.~217]{Kubert}, \(E\) is isomorphic to the curve
\(y^2+(1-c)xy-by=x^3-bx^2\), where \(b=c+c^2, c=\frac{10-2\alpha}{\alpha^2-9}\),
for some \(\alpha\in\Q\), on which \((0,0)\) has order \(6\) and \((b,bc)=2\,(0,0)\) has order \(3\). Moving the point \((b,bc)\) to \((0,0)\) and its tangent line to \(Y=0\), we get an equation \(Y^2+a_1XY+a_3Y=X^3\) (see \cite[\S4.2]{Husemoller}), where \(a_1=(\alpha^2-6\alpha+21)/(\alpha^2-9)\ne0\). With \(x=-a_1X/a_3\) and \(y=(2Y+a_1X+a_3)/a_3\) this becomes \(y^2=f_z(x)\), where \(z=a_3/a_1^3\), and we find \(z=1/D(t_0)\) for \(t_0=(\alpha-5)/4\). Thus \(E\cong E_{t_0}\), and \(t_0\) is admissible by (a), because \(E\) is non-singular.

Let now \(\varphi\colon E_{t_0}\to E_{t_0'}\) be an isomorphism, and put \(z=1/D(t_0)\), \(z'=1/D(t_0')\). Then \(\varphi(x,y)=(ax+r,\,cy)\) with \(a,c\in\Q^\times\) and \(r\in\Q\) (apply \cite[Chapter~III, Proposition~3.1]{SilvermanAEC} to the Weierstrass coordinates $(-4zx, -4zy)$, with $s = t = 0$ since neither equation has terms in $xy$ or $y$). By (a), \((0,\pm1)\) are the only rational points of order \(3\) on both curves, so that \(\varphi(0,1)=(0,\pm1)\). Hence \(r=0\), \(c=\pm1\) and \(f_z(x)=f_{z'}(ax)\). Comparing the coefficients of \(x\) gives \(a=1\), and thus \(D(t_0')=D(t_0)\). Conversely, if \(D(t_0')=D(t_0)\), then \(E_{t_0'}=E_{t_0}\).
The function \(D\) has degree \(6\) and is invariant under \(t\mapsto1/t\) and \(t\mapsto-1-t\). Hence \(D(t_0')=D(t_0)\) exactly for \(t_0'\) in the orbit of \(t_0\). The orbit of an admissible \(t_0\) has six elements, since the rational fixed points of the non-trivial elements of the group are \(0\), \(\pm1\), \(-2\), \(-\tfrac12\) and \(\infty\).

(c) Let \(\varphi\colon E'\to E''=E'/\langle 6P\rangle\). Then \(\varphi(P)\) has order \(6\) and \(\varphi(3P)\) has order \(2\). If \(R\ne 6P\) is another point of order \(2\) of \(E'\), then \(\varphi(R)\) generates the kernel of the dual isogeny. Thus it is a rational point of order \(2\), and \(\varphi(R)\ne\varphi(3P)\) because \(R-3P\) has order \(4\). Hence \(E''(\Q)\) contains \(\twotimessix\), and we conclude by Mazur's theorem.
\end{proof}

\subsection{Twists and three collinear points}
From now on \(t_0\) is admissible and \(E=E_{t_0}\). For \(d\in\Q^\times\) we write the quadratic twist as \(E^d:\ dy^2=f(x)\). A point \((x,y)\in E^d(\Q)\) corresponds to the point \((x,y\sqrt d)\) of \(E\) over \(\Q(\sqrt d)\). Whenever \(d=\delta c^2\) with \(c\ne0\), we identify \(E^d\) with \(E^\delta\) by the isomorphism \((x,y)\mapsto(x,cy)\).

We now use the parametrization of \cref{lem:model} once more, with a second parameter \(s\). This gives, at no cost, two points on a quadratic twist of \(E\), which are independent over \(\Q(s)\). The idea is to choose the twist parameter in such a way that the $x$-coordinates of the intersections of the line $y=x-1$ with the twist are precisely the roots of $f_{1/D(s)}$, which we already know by \eqref{eq:roots}. Let \(s\in\Q\setminus\{0,-1\}\) lie outside the orbit \eqref{eq:orbit} of \(t_0\), let \(h=s^2+s+1\) and \(d(s)=1-\frac{D(s)}{D(t_0)}\),
so that \(d(s)\ne0\). The line \(y=x-1\) meets \(E^{d(s)}\) where \(4x^3=D(s)(x-1)^2\), and the solutions of this equation are \(h/s^2\), \(h\) and \(h/(s+1)^2\). Hence \(E^{d(s)}\) contains the collinear points
\begin{equation}\label{eq:pair}
P_1=\Big(\frac{h}{s^2},\ \frac{s+1}{s^2}\Big),\qquad P_2=\big(h,\ s(s+1)\big),\qquad P_3'=\Big(\frac{h}{(s+1)^2},\ -\frac{s}{(s+1)^2}\Big),
\end{equation}
and \(P_1+P_2+P_3'=O\). Since \(D(s)=D(t_0)\) exactly for \(s\) in the orbit of \(t_0\), we have
\begin{equation}\label{eq:dfactor}
d(s)=-\frac{t_0^2(t_0+1)^2}{h_0^3}\cdot\frac{\prod_{\sigma}(s-\sigma)}{s^2(s+1)^2},
\end{equation}
where \(\sigma\) runs over the six elements of the orbit of \(t_0\) (see (V2)).

\subsection{Two M\"obius maps}\label{subsec:twoMobMaps}
We would like to obtain further points on the same twist.
If $(x,y)\in E^d(\Q)$ with $y\ne0$, then a rational number
$x'$ is the $x$-coordinate of another rational point on $E^d$
if and only if $f(x')/f(x)$ is a square in $\Q$.
It is therefore natural to look for rational functions $\gamma$
for which $f(\gamma(x))/f(x)$ has a particularly simple form. Let \(\gamma\) be the M\"obius transformation of order three with \(\gamma(e_1)=e_3\), \(\gamma(e_3)=e_2\), \(\gamma(e_2)=e_1\). Let \(T\) be an indeterminate. The formulas below are identities in \(\Q(T)\). We use them with \(T=t_0\) without changing the notation, and we write \(E_T\), \(B_T\) for the curves \(E_{t_0}\), \(B_{t_0}\) over \(\Q(T)\). Solving for the coefficients of \(\gamma\), we find
\begin{equation}\label{eq:gamma}
\gamma(x)=\frac{N_4x-h_0^3}{N_6x-N_5},\qquad \gamma^{-1}(x)=\frac{N_5x-h_0^3}{N_6x-N_4},
\end{equation}
where \(h_0=T^2+T+1\) and
\(N_4=T^6+4T^5+4T^4-2T^3-T^2+2T+1\),
\(N_5=T^6+2T^5-T^4-2T^3+4T^2+4T+1\),
\( N_6=T^6+3T^5-5T^3+3T+1\).
Put also \(u_0=T(T-1)(T+1)(T+2)(2T+1)\), so that the discriminant of \(f\) is \((u_0/h_0^3)^2\).

\begin{lemma}\label{lem:char}
We have
\begin{equation}\label{eq:char}
f(\gamma(x))=f(x)\Big(\frac{-u_0}{N_6x-N_5}\Big)^{3},\qquad f(\gamma^{-1}(x))=f(x)\Big(\frac{u_0}{N_6x-N_4}\Big)^{3}.
\end{equation}
\end{lemma}

\begin{proof}
Since \(\gamma\) permutes the roots of \(f\), the polynomial \(f(\gamma(x))(N_6x-N_5)^3\) is a constant multiple of \(f\), and the constant is \(-u_0^3\). The same holds for \(\gamma^{-1}\) (verification in (V3)).
\end{proof}

The two quotients
$f(\gamma(x))/f(x)$ and $f(\gamma^{-1}(x))/f(x)$
are represented by linear polynomials in $x$ (mod squares).  By this lemma, if \((x,y)\in E^d(\Q)\) and \(-u_0(N_6x-N_5)=v^2\) with \(v\in\Q^\times\), then \(\big(\gamma(x),\,yvu_0/(N_6x-N_5)^2\big)\in E^d(\Q)\), and similarly for \(\gamma^{-1}\) and \(u_0(N_6x-N_4)\).
We apply the first to \(P_1\) and the second to \(P_3'\). Put
\begin{equation}\label{eq:Q1Q2}
Q_1(s)=-u_0\big(N_6(s^2+s+1)-N_5s^2\big), \quad
Q_2(s)=u_0\big(N_6(s^2+s+1)-N_4(s+1)^2\big),
\end{equation}
so that \(-u_0\big(N_6\,h/s^2-N_5\big)=Q_1(s)/s^2\) and \(u_0\big(N_6\,h/(s+1)^2-N_4\big)=Q_2(s)/(s+1)^2\). We want $\gamma(P_1)$ and $\gamma^{-1}(P_3')$ to be rational points, so we are led to the conic and to the curve
\begin{align}
C_{t_0}&:\ Y_1^2=Q_1(s),\label{eq:C}\\
B_{t_0}&:\ Y_1^2=Q_1(s),\quad Y_2^2=Q_2(s).\label{eq:B}
\end{align}
At a point of \(B_{t_0}\) with \(s\ne0,-1\), \(d(s)\ne0\) and \(Y_1Y_2\ne0\), the twist \(E^{d(s)}\) contains, besides \(P_1\) and \(P_2\), the points
\begin{equation}\label{eq:P3P4}
P_3=\Big(\gamma(x_1),\ \frac{y_1Y_1u_0}{s\,(N_6x_1-N_5)^2}\Big),\qquad
P_4=\Big(\gamma^{-1}(x_3'),\ \frac{y_3'Y_2u_0}{(s+1)(N_6x_3'-N_4)^2}\Big),
\end{equation}
where \(P_1=(x_1,y_1)\) and \(P_3'=(x_3',y_3')\) (see (V4)). 

\subsection{Rational points on \texorpdfstring{\(C_{t_0}\)}{C} and \texorpdfstring{\(B_{t_0}\)}{B}, and an explicit field}
For the conic $C_{t_0}$, one rational point will suffice
to obtain a parametrization. The curve $B_{t_0}$, on the
other hand, has genus one, as we will see below.
We will exhibit two rational points on it, one of which
will serve as the origin and the other will be shown
to have infinite order. Let \(k_0=(T-1)(T+2)(2T+1)\) and
\[
S_0=-\frac{T^3+3T^2-1}{3T(T+1)}, \quad S_A=-\frac{T^3+2T^2-T-1}{T(T+1)},\quad 
Y_0=\frac{k_0(T^3-3T-1)}{3}, \quad  \alpha_0=\frac{k_0(T^3+3T^2-1)}{3}.
\]
Then
\begin{equation}\label{eq:pts}
Q_1(S_0)=Y_0^2,\qquad Q_2(S_0)=\alpha_0^2,\qquad Q_1(S_A)=Q_2(S_A)=u_0^2 .
\end{equation}
Thus \(C_{t_0}\) has the rational point \((S_0,Y_0)\), and \(B_{t_0}\) has the rational points
\(o=(S_0,\,-Y_0,\,\alpha_0)\), and \(a=(S_A,\,-u_0,\,u_0)\).
For every admissible \(t_0\), the polynomials \(Q_1\), \(Q_2\) have degree \(2\), and \(Q_1Q_2\) has four distinct roots, none of which lies in the orbit of \(t_0\) (see (V5)). Hence \(C_{t_0}\) is a smooth conic, parametrized by the slope \(m\) of the lines through \((S_0,Y_0)\):
\begin{equation}\label{eq:sm}
s(m)=\frac{S_0m^2-2Y_0m+\nu+\lambda S_0}{m^2-\lambda},\qquad Y_1=Y_0+m\big(s(m)-S_0\big),
\end{equation}
where \(Q_1(s)=\lambda s^2+\nu s+\nu\), i.~e. \(\lambda=-u_0T(T+1)(T^3-3T-1)\) and \(\nu=-u_0N_6\). We put \(g(m)=d(s(m))\).
The curve \(B_{t_0}\) is a cover of the \(s\)-line of degree \(4\), with group \((\Z/2\Z)^2\) generated by the sign changes of \(Y_1\) and \(Y_2\). It is branched exactly over the four roots of \(Q_1Q_2\), and over each of them there are two points, with ramification index \(2\). By the Riemann--Hurwitz formula, \(2g-2=4\cdot(-2)+4\cdot2=0\). Thus \(B_{t_0}\) is a smooth curve of genus one.

We regard \(B_T\) as an elliptic curve over \(\Q(T)\) with origin \(o\). For the explicit examples in this paper we will use a
particular rational point of $B_T$, namely the inverse \(-a\), which lies over
\begin{equation}\label{eq:S1}
s=S_1=-\frac{T^9+9T^8+45T^7+87T^6+27T^5-72T^4-60T^3-9T^2-1}{9T(T+1)N_6},
\end{equation}
and \(d(S_1(T))\) is \(D_1(T)\) times a square in \(\Q(T)\), where
\begin{equation}\label{eq:D1}
D_1=p_1p_2p_3p_4p_5p_6
\end{equation}
is squarefree of degree \(42\), with irreducible factors
\begin{align*}
p_1&=T^6-3T^5+6T^4+13T^3-6T^2-15T-5,\\
p_2&=T^6+9T^5+36T^4+61T^3+36T^2+9T+1,\\
p_3&=5T^6+15T^5+6T^4-13T^3-6T^2+3T-1,\\
p_4&=T^8+T^7+19T^6+106T^5+178T^4+106T^3+19T^2+T+1,\\
p_5&=T^8+7T^7+40T^6+43T^5-32T^4-53T^3+T^2+16T+4,\\
p_6&=4T^8+16T^7+T^6-53T^5-32T^4+43T^3+40T^2+7T+1.
\end{align*}
Choose \(c\in\Q(T)^\times\) such that \(d(S_1(T))=D_1(T)c^2\). At \(s=S_1(T)\), multiplying the \(y\)-coordinates of \(P_1,P_2,P_3,P_4\) by \(c\) gives four points on the twist of \(E_T\) by \(D_1(T)\).

The polynomial \(D_1\) has a simpler form in terms of the invariant parameter \(w=D(T)/36\): by a direct computation (V7),
\begin{equation}\label{eq:D1u}
p_1p_2p_3=(3T(T+1))^6(5w^3-6w^2+12w-8),\qquad p_4p_5p_6=(3T(T+1))^8(4w^4+9w^3+18w^2-52w+24).
\end{equation}
This gives the following statement, which summarizes the construction of this section.

\begin{proposition}\label{prop:generic}
Let \(T\) be an indeterminate, and put
\[
w=\frac{(T^2+T+1)^3}{9T^2(T+1)^2},\qquad E:\ y^2=(x-1)^2-\frac{x^3}{9w},
\]
so that \(E=E_T\) is the general elliptic curve with torsion subgroup \(\twotimessix\). Let
\[
G(w)=(5w^3-6w^2+12w-8)(4w^4+9w^3+18w^2-52w+24).
\]
Then the quadratic twist of \(E\) by \(G(w)\) has rank at least \(4\) over \(\Q(T)\).
\end{proposition}

\begin{proof}
By \eqref{eq:D1u}, \(D_1(T)=(3T(T+1))^{14}G(w)\), so that the twists of \(E_T\) by \(D_1(T)\) and by \(G(w)\) are isomorphic over \(\Q(T)\). The four points obtained from \eqref{eq:pair} and \eqref{eq:P3P4} at \(s=S_1(T)\) are independent, since their specializations at \(T=2\) are independent (see (V7)).
\end{proof}

Since \(w\) is invariant under \(T\mapsto1/T\) and \(T\mapsto-1-T\), this also shows why the class of \(D_1(t_0)\) modulo squares depends only on the curve \(E_{t_0}\). The field of \cref{thm:record} is \(\Q\big(\sqrt{D_1(t_0)}\big)\) for the value of \(t_0\) belonging to Fisher's curve. Note that the four points are defined over \(\Q(T)\); we do not claim that they are independent, or even defined, over the smaller field \(\Q(w)\).

\Cref{prop:generic} gives one explicit twist of the general curve. In the next subsection we fix an admissible rational value \(t_0\) of the parameter and vary the rational point of \(B_{t_0}\). This gives infinitely many twists of rank at least \(4\) for each fixed curve \(E_{t_0}\).

\subsection{Proofs of the general results}\label{sec:proofs}

We need two lemmata. In the first, \(\operatorname{Mor}(X,E)\) denotes the group of morphisms \(X\to E\) defined over \(\Q\), under pointwise addition, and the degree of a constant map is \(0\).

\begin{lemma}\label{lem:spec}
Let \(X\) be a smooth projective geometrically irreducible curve over \(\Q\) and let \(E\) be an elliptic curve over \(\Q\).
\begin{itemize}
\item[\textnormal{(a)}] The degree is a quadratic form on \(\operatorname{Mor}(X,E)\).
\item[\textnormal{(b)}] Let \(\varphi_1,\dots,\varphi_r\in\operatorname{Mor}(X,E)\) be such that no combination \(\sum n_i\varphi_i\) with integers \(n_i\), not all zero, is constant. Then the points \(\varphi_1(x),\dots,\varphi_r(x)\) are independent in \(E(\overline{\Q})\) for all but finitely many \(x\in X(\overline{\Q})\) of degree at most \(2\) over \(\Q\).
\end{itemize}
\end{lemma}
\begin{proof}
Taking degrees in \cite[Corollary~6.5]{Milne}
with $\mathcal L=\mathcal O_E([O])$, we obtain
\(\deg(f+g+h)+\deg f+\deg g+\deg h =\deg(f+g)+\deg(f+h)+\deg(g+h)\).
It follows that the pairing
\( \langle f,g\rangle = \frac{1}{2}(\deg(f+g)-\deg f-\deg g)\)
is symmetric and bilinear. Since $\deg(2f)=4\deg f$, we have $\langle f,f\rangle=\deg f$, proving the claim. See also \cite[Prop 1.10]{PeroMaarten1}.

For part~(b), we first observe that the $\varphi_i$ are independent modulo constant morphisms over
$\operatorname{End}_{\overline{\Q}}(E)$.
Indeed, given a constant combination $\sum_i\alpha_i\varphi_i$ with $\alpha_j\ne 0$, composing with the dual of $\alpha_j$ and summing over Galois conjugates gives a nontrivial constant combination with coefficients in $\operatorname{End}_{\Q}(E)=\Z$, a contradiction.

It follows from \cite[Theorem~4]{Viada} that the set of points $x\in X(\overline{\Q})$ for which the $\varphi_i(x)$ are linearly dependent has bounded height. The assertion now follows from the Northcott property.
\end{proof}

In the proofs below, the \(\varphi_i\) come from points of the twist of \(E\) by \(d(s)\) over the function field of \(C_{t_0}\) or \(B_{t_0}\). This twist is isotrivial, but it has no constant part, and in that situation part (b) also follows from Silverman's specialization theorem \cite{Silverman83}.

\begin{lemma}\label{lem:torsion}
Let \(K\) be a quadratic field.
\begin{itemize}
\item[\textnormal{(a)}] Let \(t_0\) be admissible. Then \(E_{t_0}(K)_\tors\) is \(\twotimessix\) or \(\Z/2\Z\times\Z/12\Z\), and the second case occurs for at most three fields \(K\), each of the form \(\Q(\sqrt\delta)\) with
\[
\delta\in\big\{\pm(t_0^2-1),\ \pm(2t_0+1),\ \pm t_0(t_0+2)\big\}.
\]
\item[\textnormal{(b)}] Let \(E'\) be an elliptic curve over \(\Q\) with torsion subgroup \(\Z/12\Z\). Then \(E'(K)_\tors\cong\Z/12\Z\), unless \(K=\Q(E'[2])\), where \(E'(K)_\tors\cong\Z/2\Z\times\Z/12\Z\).
\end{itemize}
\end{lemma}

\begin{proof}
(a) Among the groups in the list of Kamienny and Kenku--Momose, only these two contain \(\twotimessix\). The second one occurs if and only if a rational point of order \(2\) is divisible by \(2\) in \(E_{t_0}(K)\). In the model \(Y^2=\prod(X-\varepsilon_i)\), where \(\varepsilon_i=-4e_i/D(t_0)\), the point \((\varepsilon_i,0)\) is divisible by \(2\) over \(K\) if and only if \(\varepsilon_i-\varepsilon_j\) and \(\varepsilon_i-\varepsilon_k\) are squares in \(K\), where \(\{i,j,k\}=\{1,2,3\}\) \cite[Chapter~X, \S1]{SilvermanAEC}. By \eqref{eq:roots}, the classes of these two numbers modulo squares of \(\Q\) are
\[
\big(t_0^2-1,\ -(2t_0+1)\big),\qquad \big(1-t_0^2,\ -t_0(t_0+2)\big),\qquad \big(2t_0+1,\ t_0(t_0+2)\big)
\]
for \(i=1,2,3\) (see (V13)). A rational number is a square in \(\Q(\sqrt\delta)\) if and only if its class is \(1\) or \(\delta\). For each \(i\) the two classes are not both trivial, because \(E_{t_0}(\Q)\) has no point of order \(4\). Hence they are both squares in at most one quadratic field.

(b) Only \(\Z/12\Z\) and \(\Z/2\Z\times\Z/12\Z\) contain \(\Z/12\Z\), and the second case occurs if and only if \(E'[2]\subseteq E'(K)\).
\end{proof}

\begin{proof}[Proof of \cref{prop:plus3}]
Let first \(E=E_{t_0}\), and let \(L\) be the function field of \(C_{t_0}\). $L$ is a quadratic extension of \(\Q(s)\), with involution \(\rho\colon Y_1\mapsto-Y_1\). We consider the points \(P_1,P_2,P_3\) of \(E^{d(s)}\) over \(L\).

\emph{Independence in $E^{d(s)}(L)$.} We first prove the independence of $P_1$ and $P_2$ by computing the degrees of the corresponding morphisms to $E$. We then use the action of the involution $\rho$ to show that $P_3$ is independent of them. Let $Z$ be a curve with a map to the $s$-line and a function $w$ with \(w^2=d(s)\). Then a point $(x, y)$ of \(E^{d(s)}\) defined over the function field of $Z$ gives the morphism $(x, wy)\colon Z \rightarrow E$. A torsion point gives a constant morphism, and thus a point with non-constant \(x\)-coordinate is not torsion.
Let \(X_s\) be the curve \(w^2=d(s)\) over the \(s\)-line, which is geometrically irreducible since $d(s)$ has six simple zeros by \eqref{eq:dfactor}; let \(\psi_1,\psi_2\colon X_s\to E\) be the morphisms given by \(P_1,P_2\). Their \(x\)-coordinates have degree \(2\) in \(s\), hence degree \(4\) on \(X_s\), and therefore \(\deg\psi_1=\deg\psi_2=2\). The same holds for \(\psi_1+\psi_2\), which is given by \(-P_3'\). By \cref{lem:spec}(a), \(\deg(n_1\psi_1+n_2\psi_2)=2(n_1^2-n_1n_2+n_2^2)\), which is positive unless \(n_1=n_2=0\). Hence \(P_1,P_2\) are independent.
Next, the involution \(\rho\) fixes \(P_1\) and \(P_2\), and \(\rho(P_3)=-P_3\) by \eqref{eq:P3P4}. The point \(P_3\) is not torsion, since \(x_{P_3} = x_{\gamma(P_1)}=\gamma(h/s^2)\) is not constant. If \(n_1P_1+n_2P_2+n_3P_3\) is torsion, then applying \(1-\rho\) shows that \(2n_3P_3\) is torsion. Hence \(n_3=0\), and then \(n_1=n_2=0\).

\emph{Application of \Cref{lem:spec}(b).} Let \(X\) be the double cover \(w^2=d(s)\) of \(C_{t_0}\).
By \eqref{eq:dfactor} and (V5), the function \(d(s)\) has twelve
simple zeros on \(C_{t_0}\), and all its poles have even order.
Hence \(X\) is geometrically irreducible and, by the Riemann--Hurwitz
formula, has genus \(5\). The points \(P_i=(x_i,y_i)\) give morphisms
\(\varphi_i=(x_i,wy_i)\colon X\to E\).
We claim that no non-trivial integral linear combination of these
morphisms is constant. Indeed, the involution
\(\iota\colon w\mapsto-w\) sends each \(\varphi_i\) to
\(-\varphi_i\). Thus, if \(\sum n_i\varphi_i=c\) is constant,
then \(c=-c\), so that \(2\sum n_iP_i=O\).
By the independence over \(L\) proved above, all \(n_i\) vanish.

Finally, every point of \(X\) above a rational point of \(C_{t_0}\)
has degree at most \(2\) over \(\Q\). Hence \cref{lem:spec}(b)
applies and, passing back to the quadratic twist, we conclude that
\(P_1,P_2,P_3\) are independent in \(E^{d(s)}(\Q)\) for all but
finitely many \((s,Y_1)\in C_{t_0}(\Q)\).

\emph{Fields.} Let \(\delta\) be a squarefree integer. The rational points of \(C_{t_0}\) with \(d(s)\in\delta\,\Q^{\times2}\) give rational points on the curve \(\delta w^2=d(s)\) over \(C_{t_0}\), which is a twist of \(X\). By Faltings's theorem \cite{Faltings83} there are only finitely many. With \(\delta=1\) this shows that \(d(s)\) is a square only finitely often, and since \(C_{t_0}(\Q)\) is infinite, infinitely many fields occur.

By \eqref{eq:sm}, all but finitely many \(m\in\Q\) give a rational point of \(C_{t_0}\) with \(s=s(m)\), and \eqref{eq:ranksum} proves the proposition for \(E_{t_0}\), which by \cref{lem:model}(b) is every curve with torsion \(\twotimessix\). A curve with torsion \(\Z/12\Z\) is \(2\)-isogenous to some \(E_{t_0}\) by \cref{lem:model}(c), and isogenous curves have the same rank. 
\end{proof}

\begin{proposition}\label{prop:B}
Let \(t_0\) be admissible.
\begin{itemize}
\item[\textnormal{(a)}] The curve \(B_{t_0}\) in \eqref{eq:B} is a smooth curve of genus one with infinitely many rational points.
\item[\textnormal{(b)}] For all but finitely many points \((s,Y_1,Y_2)\in B_{t_0}(\Q)\), the number \(d(s)\) is not a square and the points \(P_1,P_2,P_3,P_4\) of \eqref{eq:pair} and \eqref{eq:P3P4} are independent in \(E_{t_0}^{d(s)}(\Q)\). Each quadratic field \(\Q(\sqrt{d(s)})\) arises from only finitely many points.
\end{itemize}
\end{proposition}

\begin{proof}[Proof of \cref{prop:B} and \cref{thm:plus4}]
Let \(E=E_{t_0}\), and let \(L\) now be the function field of \(B_{t_0}\). The group of \(L\) over \(\Q(s)\) is generated by \(\rho_1\colon Y_1\mapsto-Y_1\) and \(\rho_2\colon Y_2\mapsto-Y_2\). By \eqref{eq:P3P4}, \(\rho_1(P_3)=-P_3\), \(\rho_2(P_3)=P_3\), \(\rho_1(P_4)=P_4\) and \(\rho_2(P_4)=-P_4\), and \(P_4\) is not torsion because \(\gamma^{-1}(h/(s+1)^2)\) is not constant. If \(\sum n_iP_i\) is torsion, then applying \(1-\rho_1\) and \(1-\rho_2\) gives \(n_3=n_4=0\), and then \(n_1=n_2=0\) as before. Hence \(P_1,\dots,P_4\) are independent over \(L\).

The double cover \(X\colon w^2=d(s)\) of \(B_{t_0}\) is branched over \(24\) points by (V5), and thus it has genus \(13\). The two other steps of the proof of \cref{prop:plus3} apply without change and give (b). We have seen above that \(B_{t_0}\) is smooth of genus one. It remains to show that \(B_{t_0}(\Q)\) is infinite.

We claim that the point $a$ has infinite order for every admissible $t_0$. By Mazur's theorem, it suffices to show that none of the first twelve positive multiples of $a$ specializes to the origin. To check this, we pass to a Weierstrass model and examine the denominators of their $x$-coordinates. Write \(B_T\) as \(V^2=Q_2(s(m))(m^2-\lambda)^2\), using \eqref{eq:sm} and \(V=Y_2(m^2-\lambda)\). This is a quartic in \(m\) with leading coefficient \(\alpha_0^2\). The point \(o\) lies at infinity and \(a\) lies over \(m=T(T+1)(T^3+3T^2-1)\). The standard formulas give a Weierstrass model of $(B_T,o)$ over $\Q(T)$. At every admissible $t_0$ its coefficients have no poles and its discriminant is non-zero. Moreover, none of the rational functions $x(ka)$, $k=1,\ldots,12$, has a pole at such a $t_0$ (see (V6)). Thus none of these multiples specializes to the origin, which proves \cref{prop:B}.

By \cref{prop:B} and \eqref{eq:ranksum}, \(\rank E(K)\ge\rank E(\Q)+4\) for infinitely many quadratic fields \(K=\Q(\sqrt{d(s)})\). The statement on torsion in \cref{thm:plus4} is \cref{lem:torsion}(a), and infinitely many fields remain after removing the exceptional ones. This proves \cref{thm:plus4} for the curves with torsion \(\twotimessix\), by \cref{lem:model}(b).
Finally, let \(E'\) have torsion \(\Z/12\Z\). By \cref{lem:model}(c), \(E'\) is \(2\)-isogenous to \(E_{t_0}\) for an admissible \(t_0\). Then \(\rank E'(F)=\rank E_{t_0}(F)\) for every field \(F\), which gives the statement on the rank, and the statement on torsion is \cref{lem:torsion}(b).
\end{proof}

\section{The curve of rank at least eight}\label{sec:record}

Independence of points is proved by reduction modulo primes. Let \(\mathcal{E}\) be an elliptic curve over \(\Q\), let \(R_1,\dots,R_n\in\mathcal{E}(\Q)\), and let \(\ell\) be a prime not dividing the order of \(\mathcal{E}(\Q)_\tors\). If \(p\) is a prime of good reduction such that \(\ell\) divides \(N_p=\#\mathcal{E}(\F_p)\) exactly once, then \(R\mapsto (N_p/\ell)\,\overline R\) is a homomorphism from \(\mathcal{E}(\Q)\) to a group of order \(\ell\), which is trivial on torsion. If, for \(k\) such primes \(p\), the \(k\times n\) matrix of the values at \(R_1,\dots,R_n\) has rank \(n\) over \(\F_\ell\), then the \(R_i\) are independent: a relation \(\sum c_iR_i\in\mathcal{E}(\Q)_\tors\) may be divided by \(\ell\) as long as all \(c_i\) are divisible by \(\ell\), and then it gives a non-zero vector in the kernel.

\begin{proof}[Proof of \cref{thm:record}]
Fisher's curve \(E\) is \(2\)-isogenous to \(E_{t_0}\) with
\[
t_0=\frac{544765}{509387}:
\]
if \(P\) generates \(E(\Q)_\tors\), then \(E/\langle 6P\rangle\cong E_{t_0}\).
Let \(R_1,\dots,R_4\in E(\Q)\) be the four points of infinite order given in \repo{verify.gp} (see \cite{DujellaTors}).
With \(\ell=5\) and \(p=47,61,101,103\), where \(\#E(\F_p)=60,60,120,120\), the matrix above has rank \(4\). Thus \(\rank E(\Q)\ge4\) (see (V9)).

For the twist we use \eqref{eq:S1}. Here
\begin{equation}\label{eq:s1}
s_1=S_1(t_0)=-\frac{180796453150160610956091189843722063743785231130620323}{174108765880890813939025752811153207346352823000544760},
\end{equation}
and \(D_1(t_0)\) is \(d_0\) times a square, where \(d_0\) is the integer \eqref{eq:d0}, and all its \(21\) factors are proven primes (see (V10)). With \(h_1=s_1^2+s_1+1\), the twist \(E_{t_0}^{d_0}\colon d_0y^2=f(x)\) contains four rational points with \(x\)-coordinates
\begin{equation}\label{eq:xs}
x_1=\frac{h_1}{s_1^2},\quad x_2=h_1,\quad x_3=\gamma\Big(\frac{h_1}{s_1^2}\Big),\quad x_4=\gamma^{-1}\Big(\frac{h_1}{(s_1+1)^2}\Big),
\end{equation}
whose numerators and denominators have about \(107\) digits. The twist has no rational point of order \(3\), because it has \(64\) points over \(\F_{61}\). With \(\ell=3\) and \(p=53,71,83,89\), where the numbers of points are \(60,84,96,84\), the matrix has rank \(4\). Thus \(\rank E_{t_0}^{d_0}(\Q)\ge4\) (see (V11)). The twist \(E^{d_0}\) is isogenous to \(E_{t_0}^{d_0}\), and \eqref{eq:ranksum} gives \(\rank E(K)\ge8\).

The field \(\Q(E[2])\) is \(\Q(\sqrt{2\,947\,271\,015})\), which is real, while \(K\) is imaginary. By \cref{lem:torsion}(b), \(E(K)_\tors\cong\Z/12\Z\). This agrees with a direct computation: the greatest common divisor of \(\#E(\F_p)\) over the primes \(5\le p\le3000\) of good reduction that split in \(K\) is \(12\) (see (V12)). The last assertion is \cref{thm:plus4}.
\end{proof}

\begin{proof}[Proof of \cref{cor:ties}]
The five curves are the curves \(E_{t_0}\) for the values of \(t_0\) in \cref{tab:ties}. For each of them, six points of \(E_{t_0}(\Q)\) are given in \repo{verify.gp}, in the coordinates of the reduced minimal Weierstrass model of \(E_{t_0}\) (see \cite{DujellaTors}). Let \(d\) be the squarefree part of \(D_1(t_0)\) and put \(s=S_1(t_0)\). Multiplying the \(y\)-coordinates of \(P_1,P_2,P_3,P_4\) in \eqref{eq:pair} and \eqref{eq:P3P4} by a rational square root of \(d(s)/d\) gives four points on the twist by \(d\). Both sets are shown to be independent as above, and \(d\) lies in none of the six classes of \cref{lem:torsion}(a) (see (V13)). The last assertion is \cref{thm:plus4}.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{clccc}
\toprule
 & \(t_0\) & digits of \(d\) & sign of \(d\) & root number of \(E_{t_0}^{d}\) \\
\midrule
1 & \(136250/29601\) & \(219\) & \(+\) & \(+1\) \\
2 & \(474331/100096\) & \(235\) & \(+\) & \(-1\) \\
3 & \(4888448/758765\) & \(277\) & \(+\) & \(+1\) \\
4 & \(65281/54720\) & \(209\) & \(-\) & \(+1\) \\
5 & \(2457216/292825\) & \(271\) & \(+\) & \(-1\) \\
\bottomrule
\end{tabular}
\caption{The five curves \(E_{t_0}\) with torsion \(\twotimessix\) and rank at least \(6\) over \(\Q\), and the squarefree part \(d\) of \(D_1(t_0)\). Over \(\Q(\sqrt d)\) the rank is at least \(10\).}
\label{tab:ties}
\end{table}

\section{Concluding remarks}

We first make three remarks, which we state without proofs.

\emph{What the method does not give.} One may ask for a fifth point, by applying another M\"obius transformation permuting the roots of \(f\) to one of the points \eqref{eq:pair}. Each such choice gives a condition of the form ``a quadratic polynomial in \(s\) is a square'', and the conics obtained in this way have pairwise disjoint branch points. Three distinct conditions therefore define a curve of genus \(5\), which has only finitely many rational points. Thus, for fixed \(t_0\), this construction cannot give a fifth independent point on infinitely many twists. It leaves open the possibility of a fifth point in individual cases, including those of \cref{rem:conditional}. By \cref{prop:B}, only finitely many points of \(B_{t_0}(\Q)\) can give a square value of \(d(s)\). In the initial two-point construction square values do occur. For instance, \(t_0=27/11\) and \(s=22/17\) give \(d(s)=(140/221)^2\), although here \(Q_1(s)\) and \(Q_2(s)\) are both negative (see (V16)).

\emph{Other torsion groups.} The points \(P_1,P_2\) of \eqref{eq:pair} exist on the twist by \(1-D(s)z\) of \(y^2=f_z(x)\) for every \(z\in\Q\setminus\{0,1/27\}\), provided that \(s\ne0,-1\) and \(1-D(s)z\ne0\). They give two independent points on infinitely many twists of every elliptic curve over \(\Q\) with a rational point of order \(3\) and non-zero \(j\)-invariant, and there is a similar construction for the curves \(y^2=x(x^2+ax+b)\) with \(ab(a^2-4b)\ne0\) (compare \cite{Mestre92} and \cite[Corollary~3.3]{RS01}). For curves with torsion \(\Z/2\Z\times\Z/8\Z\), M\"obius maps permuting the points of order \(2\) give three independent points on twists with a rational parameter, as in \cref{prop:plus3} (see \cite[Theorem~4.3]{RS01}). These constructions are not detailed here.

\emph{A curve with torsion \(\Z/3\Z\times\Z/6\Z\).}
We add one more example. The elliptic curve
\begin{equation}\label{eq:z3z6}
y^2=x^3+4561344526437933\,x^2+1793784372661942865866045449216\,x
\end{equation}
has torsion subgroup \(\Z/3\Z\times\Z/6\Z\) and rank \(6\) over \(\Q(\sqrt{-3})\): its rank over \(\Q\) is \(3\), and the rank of its twist by \(-3\) is \(3\).
The torsion subgroup and the two lower bounds, by three independent points in each case, are verified in (V15). The upper bounds come from \(2\)-descents, which we carried out in PARI/GP, Magma and Sage and which are not part of \repo{verify.gp}.
This rank equals the value listed for this torsion group in \cite{DujellaQuad}, which goes back to \cite{JukicBokun11}.

\subsection{Possible improvements}\label{sec:improvements}

\emph{Imaginary quadratic fields.}
In \cref{thm:record} one can take infinitely many \emph{imaginary} quadratic fields. For Fisher's parameter \(t_0\), the point \(-a\) of \(B_{t_0}\) lies over \(s_1\) and \(d(s_1)<0\). Since \(a\) has infinite order, compactness of \(B_{t_0}(\mathbb R)\) gives a convergent subsequence of distinct multiples of \(a\). Taking differences and translating by \(-a\) gives infinitely many rational points arbitrarily close to \(-a\), where \(d(s)<0\) by continuity. By \cref{prop:B} these points yield infinitely many imaginary quadratic fields, and \eqref{eq:ranksum} gives rank at least \(8\) over all but finitely many of them. The only exceptional field for torsion, \(\Q(E[2])\), is real.

\emph{The explicit twist.}
For every \(t\in\Q\), \(D_1(t)\) is a nonsquare in \(\Q_3\). Indeed, \(D_1(0)=D_1(-1)=20\), so the residue is \(2\) for \(t\equiv0,-1\pmod3\). If \(v_3(t)<0\), use \(D_1(1/t)=t^{-42}D_1(t)\). In the remaining case put \(t=1+3u\), with \(u\in\Z_3\). Substituting \(1+3X\) into \(p_1,\ldots,p_6\) and dividing by \(9,9,9,27,27,27\), respectively, gives integer polynomials congruent to \(2,2,1,1,1,1\) modulo \(3\). Thus \(D_1(1+3X)\equiv3^{15}\pmod{3^{16}}\) and \(v_3(D_1(t))=15\) (see (V16)).

\emph{Exceptional fields.}
For \(E(\Q)_\tors\cong\twotimessix\), the bound of three exceptional fields in \cref{lem:torsion}(a) can be reduced to one. Indeed, the only possible larger group is \(\Z/2\Z\times\Z/12\Z\), and Gonz\'alez-Jim\'enez and Tornero \cite[Theorem~2]{GJT16} show that this growth occurs over at most one quadratic field for a fixed \(E\).

\emph{Odd rank.}
The conditional value of \cref{rem:conditional} also holds over infinitely many quadratic fields. Let \(E\) be Fisher's curve and \(t_0\) its parameter, and regard \(d(s)\) as a rational function on \(B_{t_0}\). The point \(-a\) lies over \(s_1\), it is neither a zero nor a pole of \(d(s)\), and the twist of \(E_{t_0}\) by \(d(s_1)\) has root number \(-1\). By \cite[Lemmas~4.4 and~4.5]{RS07}, applied to \(E_{t_0}\), \(B_{t_0}\), the function \(d(s)\) and the point \(-a\), there are infinitely many points \(b\in B_{t_0}(\Q)\), arbitrarily close to \(-a\) in \(B_{t_0}(\mathbb R)\), for which the twist by \(d(s(b))\) has root number \(-1\). By \cref{prop:B}, all but finitely many of these twists have rank at least \(4\), and they give infinitely many quadratic fields, which are imaginary for \(b\) close to \(-a\). Hence, if the parity conjecture holds for the quadratic twists of \(E\), then \(\rank E(K)\ge 9\) and \(E(K)_\tors\cong\Z/12\Z\) for infinitely many quadratic fields \(K\) (compare \cite[Theorem~5.1]{RS07}). As in \cref{rem:conditional}, it suffices that the \(2\)-primary parts of the Tate--Shafarevich groups of these twists are finite. In the same way, the second and the fifth curve of \cref{tab:ties} have rank at least \(11\) and torsion subgroup \(\twotimessix\) over infinitely many quadratic fields, under the same assumption.

\section{The verification file}\label{sec:verification}

The file \repo{verify.gp} verifies the following statements, starting from the formulas of this paper, and its output is \repo{verify.log}. Identities are verified exactly, in \(\Q(T)\) or in the indicated field. As a control, the file also confirms that a dependent set of points and a wrong prime factor of \(d_0\) are rejected.
\begin{list}{}{\setlength{\labelwidth}{2.6em}\setlength{\leftmargin}{3.1em}\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}
\item[(V1)] The identities used in the proof of \cref{lem:model}, and the fact that the orbit \eqref{eq:orbit} has six elements.
\item[(V2)] The points \eqref{eq:pair} lie on \(E^{d(s)}\), and \eqref{eq:dfactor} holds.
\item[(V3)] The maps \eqref{eq:gamma} permute the roots of \(f\) as stated and are inverse to each other, and \eqref{eq:char} holds.
\item[(V4)] The two identities after \eqref{eq:Q1Q2}, and the points \eqref{eq:P3P4} lie on \(E^{d(s)}\) over \(B_{t_0}\).
\item[(V5)] \eqref{eq:pts} and \eqref{eq:sm}. For every admissible \(t_0\), \(Q_1\) and \(Q_2\) have degree \(2\) and \(Q_1Q_2\) has four distinct roots, none in the orbit of \(t_0\).
\item[(V6)] The quartic model of \(B_T\) and the point \(a\) on it. For every admissible \(t_0\), the Weierstrass model of \((B_{t_0},o)\) is non-singular and \(ka\ne o\) for \(k=1,\dots,12\).
\item[(V7)] \eqref{eq:S1} and the statements on \(D_1\) in \eqref{eq:D1} and after it. At \(T=2\) the four points are independent (\(\ell=3\)).
\item[(V8)] (Not used in the proofs.) For the curve \(E'_\tau\) with a point \(P\) of order \(12\) in Tate normal form, \(E'_\tau/\langle 6P\rangle\cong E_{t_0}\) with \(t_0=(2\tau-1)^2/(2\tau(1-\tau))\).
\item[(V9)] Fisher's curve is \(E'_{859/266}\), with minimal model \eqref{eq:fisher} and torsion \(\Z/12\Z\), and \(E/\langle 6P\rangle\cong E_{t_0}\). The points \(R_1,\dots,R_4\) are independent (\(\ell=5\), \(p=47,61,101,103\)).
\item[(V10)] The factorization \eqref{eq:d0}, with primality proofs, and \eqref{eq:s1}.
\item[(V11)] The points with \(x\)-coordinates \eqref{eq:xs} lie on \(E_{t_0}^{d_0}\) and are independent (\(\ell=3\), \(p=53,71,83,89\), and again with \(\ell=5\)), and \(\#E_{t_0}^{d_0}(\F_{61})=64\).
\item[(V12)] \(\Q(E[2])=\Q(\sqrt{2\,947\,271\,015})\), and the greatest common divisor in the proof of \cref{thm:record}.
\item[(V13)] The data of \cref{tab:ties} and the statements in the proof of \cref{cor:ties} (\(\ell=5\) over \(\Q\), \(\ell=3\) and \(\ell=5\) on the twists, whose torsion has order prime to \(15\)), and the square classes in the proof of \cref{lem:torsion}(a).
\item[(V14)] The root numbers in \cref{rem:conditional} and in \cref{tab:ties}.
\item[(V15)] The curve \eqref{eq:z3z6}: its torsion subgroup over \(\Q(\sqrt{-3})\) and the two lower bounds for the rank (\(\ell=5\)).
\item[(V16)] The numerical statements of the concluding remarks: the square value of \(d(s)\) at \(t_0=27/11\), \(s=22/17\), the sign of \(d(s_1)\), and the \(3\)-adic computation for \(D_1\).
\end{list}

\section*{Declaration of generative AI in the manuscript preparation}
The author's starting mathematical input was suggesting that the curves already listed on Dujella's webpages \cite{DujellaTors} be tested over quadratic fields in which they might gain both torsion and independent points of infinite order.
AI agents obtained the new results in this paper. Claude (Fable 5.2 High; Anthropic) selected the curve and the field in \cref{thm:record}, developed the proofs and carried out the computations. It also wrote the PARI/GP code and the first draft of the manuscript. Codex (OpenAI) checked the arguments and computations and revised the manuscript, including \Cref{sec:improvements} (except the final paragraph there, again by author and Claude Fable 5.2). The author spent a few days rewriting the paper and trying to include all the relevant references.

\section*{Acknowledgements}
This work was supported by the Croatian Science Foundation [IP-2022-10-5008]; the institutional project of the University of Zagreb Faculty of Civil Engineering ``GEM -- Graphs, elliptic and modular curves'', under the programme line for enhancing scientific excellence, financed through the National Recovery and Resilience Plan 2021--2026 and funded by the European Union -- NextGenerationEU; and the project ``Implementation of cutting-edge research and its application as part of the Scientific Center of Excellence for Quantum and Complex Systems, and Representations of Lie Algebras'' [PK.1.1.10.0004], co-financed by the European Union through the European Regional Development Fund -- Competitiveness and Cohesion Programme 2021--2027.

\section*{Data availability}
The code and the output underlying this article are at \url{https://github.com/NikolaAdzaga/rank_geq_8-Z12}: the files \repo{verify.gp} and its log, together with the Magma file \repo{rank_geq_8_Z12.m} and its log.

\printbibliography

@article{BBDN14,
  author  = {Bosman, Johan and Bruin, Peter and Dujella, Andrej and Najman, Filip},
  title   = {Ranks of elliptic curves with prescribed torsion over number fields},
  journal = {Int. Math. Res. Not. IMRN},
  year    = {2014},
  number  = {11},
  pages   = {2885--2923},
  shorthand = {BBDN14},
}

@article{ADJBP14,
  author  = {Aguirre, Julián and Dujella, Andrej and Juki\'c Bokun, Mirela and Peral, Juan Carlos},
  title   = {High rank elliptic curves with prescribed torsion group over quadratic fields},
  journal = {Period. Math. Hungar.},
  volume  = {68},
  year    = {2014},
  pages   = {222--230},
  shorthand = {ADJ-BP}
}

@article{PeroMaarten1,
  author  = {Derickx, Maarten and Orli{\'c}, Petar},
  title   = {Modular curves $X_0(N)$ with infinitely many quartic points},
  journal = {Research in Number Theory},
  year    = {2024},
  volume  = {10},
  pages   = {42},
  doi     = {10.1007/s40993-024-00525-6}
}

@misc{DujellaQuad,
  author       = {Dujella, Andrej},
  title        = {High rank elliptic curves with prescribed torsion over quadratic fields},
  howpublished = {\url{https://web.math.pmf.unizg.hr/~duje/tors/torsquad.html}},
  note         = {Accessed December 2026},
  shorthand    = {Duj2}
}

@misc{DujellaTors,
  author       = {Dujella, Andrej},
  title        = {High rank elliptic curves with prescribed torsion},
  howpublished = {\url{https://web.math.pmf.unizg.hr/~duje/tors/tors.html}},
  note         = {Accessed December 2026},
  shorthand    = {Duj1}
}

@article{Faltings83,
  author  = {Faltings, Gerd},
  title   = {Endlichkeitss\"atze f\"ur abelsche {V}ariet\"aten \"uber {Z}ahlk\"orpern},
  journal = {Invent. Math.},
  volume  = {73},
  year    = {1983},
  pages   = {349--366}
}

@book{Husemoller,
  author    = {Husem{\"o}ller, Dale},
  title     = {Elliptic Curves},
  edition   = {2},
  series    = {Graduate Texts in Mathematics},
  volume    = {111},
  publisher = {Springer-Verlag New York},
  year      = {2004},
  isbn      = {978-0-387-95490-5},
  doi       = {10.1007/b97292},
  url       = {https://link.springer.com/book/10.1007/b97292}
}

@article{JukicBokun11,
  author  = {Juki\'c Bokun, Mirela},
  title   = {On the rank of elliptic curves over {$\mathbb{Q}(\sqrt{-3})$} with torsion groups {$\mathbb{Z}/3\mathbb{Z}\times\mathbb{Z}/3\mathbb{Z}$} and {$\mathbb{Z}/3\mathbb{Z}\times\mathbb{Z}/6\mathbb{Z}$}},
  journal = {Proc. Japan Acad. Ser. A Math. Sci.},
  volume  = {87},
  year    = {2011},
  pages   = {61--64}
}

@article{Kamienny92,
  author  = {Kamienny, Sheldon},
  title   = {Torsion points on elliptic curves and $q$-coefficients of modular forms},
  journal = {Invent. Math.},
  volume  = {109},
  year    = {1992},
  pages   = {221--229}
}

@article{KenkuMomose88,
  author  = {Kenku, Monsur A. and Momose, Fumiyuki},
  title   = {Torsion points on elliptic curves defined over quadratic fields},
  journal = {Nagoya Math. J.},
  volume  = {109},
  year    = {1988},
  pages   = {125--149}
}

@article{Kubert,
author = {Kubert, Daniel Sion},
title = {Universal Bounds on the Torsion of Elliptic Curves},
journal = {Proceedings of the London Mathematical Society},
volume = {s3-33},
number = {2},
pages = {193-237},
doi = {https://doi.org/10.1112/plms/s3-33.2.193},
url = {https://londmathsoc.onlinelibrary.wiley.com/doi/abs/10.1112/plms/s3-33.2.193},
eprint = {https://londmathsoc.onlinelibrary.wiley.com/doi/pdf/10.1112/plms/s3-33.2.193},
year = {1976}
}

@article{Mazur77,
  author  = {Mazur, Barry},
  title   = {Modular curves and the {E}isenstein ideal},
  journal = {Publ. Math. Inst. Hautes \'Etudes Sci.},
  volume  = {47},
  year    = {1977},
  pages   = {33--186}
}

@article{Mestre92,
  author  = {Mestre, Jean-Fran\c{c}ois},
  title   = {Rang de courbes elliptiques d'invariant donn\'e},
  journal = {C. R. Acad. Sci. Paris S\'er. I Math.},
  volume  = {314},
  year    = {1992},
  pages   = {919--922}
}

@incollection{Milne,
  author    = {Milne, J. S.},
  title     = {Abelian varieties},
  booktitle = {Arithmetic Geometry},
  editor    = {Cornell, Gary and Silverman, Joseph H.},
  publisher = {Springer-Verlag},
  address   = {New York},
  year      = {1986},
  pages     = {103--150},
  doi       = {10.1007/978-1-4613-8655-1_5}
}

@article{Monsky96,
  author  = {Monsky, Paul},
  title   = {Generalizing the {B}irch--{S}tephens theorem. {I}. {M}odular curves},
  journal = {Math. Z.},
  volume  = {221},
  year    = {1996},
  pages   = {415--420}
}

@article{RS01,
  author  = {Rubin, Karl and Silverberg, Alice},
  title   = {Rank frequencies for quadratic twists of elliptic curves},
  journal = {Experiment. Math.},
  volume  = {10},
  year    = {2001},
  pages   = {559--569}
}

@incollection{RS07,
  author    = {Rubin, Karl and Silverberg, Alice},
  title     = {Twists of elliptic curves of rank at least four},
  booktitle = {Ranks of Elliptic Curves and Random Matrix Theory},
  series    = {London Math. Soc. Lecture Note Ser.},
  volume    = {341},
  publisher = {Cambridge Univ. Press},
  year      = {2007},
  pages     = {177--188}
}

@article{Silverman83,
  author  = {Silverman, Joseph H.},
  title   = {Heights and the specialization map for families of abelian varieties},
  journal = {J. Reine Angew. Math.},
  volume  = {342},
  year    = {1983},
  pages   = {197--211}
}

@book{SilvermanAEC,
  author    = {Silverman, Joseph H.},
  title     = {The Arithmetic of Elliptic Curves},
  edition   = {Second},
  series    = {Graduate Texts in Mathematics},
  volume    = {106},
  publisher = {Springer, Dordrecht},
  year      = {2009}
}

@misc{PARI,
  author       = {{The PARI~Group}},
  title        = {{PARI/GP} version \texttt{2.17.3}},
  organization = {Univ. Bordeaux},
  year         = {2025},
  howpublished = {\url{https://pari.math.u-bordeaux.fr/}}
}

@article{GJT16,
  author  = {Gonz{\'a}lez-Jim{\'e}nez, Enrique and Tornero, Jos{\'e} M.},
  title   = {Torsion of rational elliptic curves over quadratic fields {II}},
  journal = {Rev. R. Acad. Cienc. Exactas F{\'i}s. Nat. Ser. A Mat. RACSAM},
  volume  = {110},
  year    = {2016},
  pages   = {121--143},
  doi     = {10.1007/s13398-015-0223-9}
}

@article{BCDT01,
  author  = {Breuil, Christophe and Conrad, Brian and Diamond, Fred and Taylor, Richard},
  title   = {On the modularity of elliptic curves over {$\mathbf{Q}$}: Wild {$3$}-adic exercises},
  journal = {J. Amer. Math. Soc.},
  volume  = {14},
  number  = {4},
  year    = {2001},
  pages   = {843--939},
  doi     = {10.1090/S0894-0347-01-00370-8},
  shorthand = {BCDT01}
}

@article{DD10,
  author  = {Dokchitser, Tim and Dokchitser, Vladimir},
  title   = {On the {Birch-Swinnerton-Dyer} quotients modulo squares},
  journal = {Ann. of Math. (2)},
  volume  = {172},
  number  = {1},
  year    = {2010},
  pages   = {567--596},
  doi     = {10.4007/annals.2010.172.567}
}

@article{Mestre98,
  author  = {Mestre, Jean-Fran\c{c}ois},
  title   = {Rang de certaines familles de courbes elliptiques d'invariant donn{\'e}},
  journal = {C. R. Acad. Sci. Paris S{\'e}r. I Math.},
  volume  = {327},
  number  = {8},
  year    = {1998},
  pages   = {763--764},
  doi     = {10.1016/S0764-4442(98)80166-3}
}

@article{Viada,
  author   = {Viada, Evelina},
  title    = {The intersection of a curve with algebraic subgroups
              in a product of elliptic curves},
  journal  = {Ann. Sc. Norm. Super. Pisa Cl. Sci. (5)},
  volume   = {2},
  number   = {1},
  year     = {2003},
  pages    = {47--75},
  mrnumber = {1990974},
  url      = {https://www.numdam.org/item/ASNSP_2003_5_2_1_47_0/}
}

\end{document}